\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Prb}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\Nb}{N}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\eps}{\varepsilon}

\title{Packing typically occurring graphs:\\
the fixed-pair conjecture of Friedgut, Kahn and Wigderson}
\author{Sebastian Ben Daniel\\
\small Ben-Gurion University of the Negev\\
\small \texttt{sebastia@post.bgu.ac.il}}
\date{January 3, 2027}

\begin{document}
\maketitle

\begin{abstract}
Friedgut, Kahn and Wigderson conjectured (Conjecture~4.4 of their paper on
randomized subcube partitions) that for every $\alpha>0$ and all large $n$,
any two $n$-vertex graphs that each occur in $G(n,1/2)$ with probability at
least $\alpha$ can be placed edge-disjointly on the same vertex set. They also
asked how fast $\alpha=\alpha(n)$ may tend to zero. We prove the conjecture in
a quantitative form. For every fixed $\gamma\in(0,1/2]$ there is a constant
$C_\gamma$ such that, for $p\in[\gamma,1-\gamma]$ and all large $n$, two
$n$-vertex graphs pack whenever the first occurs in $G(n,p)$ and the second in
$G(n,1-p)$ with probability at least $\exp(-n^{1-C_\gamma/\log\log n})$. In
particular every bound of the form $\exp(-n^{1-\eta})$ with $\eta>0$ fixed
suffices, while $2^{-\Theta(n)}$ does not. The main new tool turns an
appearance probability into a randomized choice of a vertex that is
compatible with a random adjacency pattern on a prescribed set of
high-degree vertices and whose distribution is within a constant factor of
uniform. Choosing complementary patterns for the two graphs places all
high-degree vertices of both at once; random greedy embeddings and a
switching argument finish the packing.

We also prove two results for families of graphs, the setting of the other
packing conjectures of Friedgut, Kahn and Wigderson. Families with at most
$\exp(\tfrac12 n^{1-C_\gamma/\log\log n})$ isomorphism types reduce to the
theorem above. For families with arbitrarily many isomorphism types we
prove a separate, elementary inequality: if both families occur with
probability at least $\rho_0$ and every member has a vertex cover of size
at most $a$, respectively $b$, then some two members pack as soon as
$ab\log n\le n/(8+4\log(1/\rho_0))$, for any $p$. Finally, if $G(n,p)$
typically contains a witness of a monotone graph property $f$ with a
vertex cover of size $a$, then the bounded-error randomized query
complexity of $f$ is $\Omega(n^2(1-p)^a/a)$.
\end{abstract}



\section{Introduction}

Two graphs $P$ and $Z$ on $n$ vertices \emph{pack} if there is a bijection
$\phi\colon V(P)\to V(Z)$ such that $xy\in E(P)$ implies
$\phi(x)\phi(y)\notin E(Z)$; equivalently, $P$ embeds in the complement of
$Z$. Packing enters lower bounds for the randomized query complexity of
monotone graph properties through a simple duality: a graph with the property
and a graph with the dual property never pack (see
Section~\ref{sec:consequences}), so theorems that force packing rule out
small witnesses on both sides at once.

Friedgut, Kahn and Wigderson \cite{fkw} used this idea to prove a lower bound
of $\Omega(n^2/\max\{pn,\log n\})$ for a monotone graph property with critical
probability $p$, and closed their paper with several conjectures on packing
graphs that have a reasonable chance of appearing in a random graph. The
classical obstructions to packing, such as a perfect matching against a star
with $n-1$ leaves, use vertices of degree that such graphs do not have, and
the classical sufficient conditions, such as that of Sauer and Spencer
\cite{sauer} ($2\Delta(P)\Delta(Z)<n$) or its relatives
\cite{be,bkn}, do not apply either: a graph that appears in $G(n,1/2)$ with
constant probability has only $O(n\log n)$ edges but may have vertices of
degree close to $n/2$.

For an $n$-vertex graph $J$ and $q\in(0,1)$ write
\[
 \mu_q(J)=\Prb\bigl[\,G(n,q)\text{ contains a copy of }J\,\bigr],
\]
where a copy is a not necessarily induced subgraph isomorphic to $J$; in
other words, some bijection from $V(J)$ to the vertex set of $G(n,q)$ maps
every edge of $J$ to an edge. Write $\mu=\mu_{1/2}$.

\begin{conjecture}[Friedgut, Kahn and Wigderson {\cite[Conjecture~4.4]{fkw}}]
\label{conj:fkw}
For each $\alpha>0$ and all sufficiently large $n$, any two $n$-vertex graphs
$G,H$ with $\mu(G)\ge\alpha$ and $\mu(H)\ge\alpha$ pack.
\end{conjecture}

The authors of \cite{fkw} point out that the case $\alpha>1/2$ is easy
(Remark~\ref{rem:half} below) and ask how quickly $\alpha=\alpha(n)$ can tend
to zero. We prove the conjecture, and answer the second question up to a
factor $n^{O(1/\log\log n)}$ in $\log(1/\alpha)$.

\begin{theorem}\label{thm:main}
For every $\gamma\in(0,1/2]$ there are $C_\gamma>0$ and $n_0(\gamma)$ such
that the following holds for all $n\ge n_0(\gamma)$ and all
$p\in[\gamma,1-\gamma]$. If $P$ and $Z$ are $n$-vertex graphs with
\[
 \mu_p(P)\ge\alpha_n\quad\text{and}\quad\mu_{1-p}(Z)\ge\alpha_n,
 \qquad\text{where}\quad
 \alpha_n=\exp\bigl(-n^{1-C_\gamma/\log\log n}\bigr),
\]
then $P$ and $Z$ pack.
\end{theorem}

Since $C_\gamma/\log\log n\to0$, the hypothesis is weaker than any
stretched-exponential bound with exponent below one.

\begin{corollary}\label{cor:eta}
Fix $\gamma\in(0,1/2]$ and $\eta>0$. For all sufficiently large $n$ and all
$p\in[\gamma,1-\gamma]$, any two $n$-vertex graphs $P,Z$ with
$\mu_p(P)\ge\exp(-n^{1-\eta})$ and $\mu_{1-p}(Z)\ge\exp(-n^{1-\eta})$ pack.
In particular {\rm(}$\gamma=p=1/2${\rm)} Conjecture~\ref{conj:fkw} holds.
\end{corollary}

\begin{remark}\label{rem:half}
If $\mu_p(P)+\mu_{1-p}(Z)>1$ then $P$ and $Z$ pack, for any $n$: the
complement of $G(n,p)$ is distributed as $G(n,1-p)$, so with positive
probability $G(n,p)$ contains a copy of $P$ while its complement contains a
copy of $Z$. For $p=1/2$ this is the observation of \cite{fkw}. The content of
Theorem~\ref{thm:main} is that the threshold $1/2$ can be replaced by a
quantity that is nearly exponentially small.
\end{remark}

\begin{remark}\label{rem:star}
An exponentially small bound is not enough. For even $n$, the star with $n-1$
leaves and a perfect matching do not pack (the image of the centre has a
matching partner, whose preimage is a leaf), while
$\mu(\text{star})\ge2^{-(n-1)}$ and $\mu(\text{matching})\ge2^{-n/2}$, as one
sees by fixing one placement of each graph. So the best possible
$\alpha(n)$ in Conjecture~\ref{conj:fkw} lies between
$\exp(-n^{1-C_{1/2}/\log\log n})$ and $2^{-n+1}$.
\end{remark}

\begin{remark}\label{rem:monotone}
Containing a copy of $J$ is an increasing event, so $\mu_q(J)$ is
nondecreasing in $q$. Hence Theorem~\ref{thm:main} also covers graphs with
$\mu_p(P)\ge\alpha_n$ and $\mu_{p'}(Z)\ge\alpha_n$ whenever $p+p'\le1$ and
$p,p'\le1-\gamma$: if $p,p'\le1/2$ apply the theorem at density $1/2$, and
otherwise at density $\max\{p,p'\}$ for the graph with the larger density.
\end{remark}

\paragraph{Outline of the proof.}
The hypothesis is used in two ways. The first is standard: a graph $J$ with
$\mu_q(J)\ge\alpha_n$ has $O(n\log n)$ edges, is $\sqrt n$-degenerate, and
every set of at most $L\approx4\log n/\log\log n$ of its vertices has
$n^{1-o(1)}$ common nonneighbours (Lemma~\ref{lem:typical}). These properties
do not by themselves say where to put vertices of very large degree.

The second use is the heart of the argument. Fix a set $B$ of vertices of
$J$ and look at a copy of $J$ in $G(n,q)$. Every host vertex outside the
image of $B$ carries an adjacency pattern towards that image, these patterns
are independent with independent Bernoulli($q$) bits, and the vertex of $J$
sitting at the host vertex must have all its neighbours in $B$ among the ones
of the pattern. So a copy of $J$ is, among other things, a system of
distinct representatives for $n-|B|$ independent random patterns. A Hall-type
condition must therefore hold in probability, and max-flow/min-cut converts
it into a randomized rule that, given a random pattern, returns a compatible
vertex of $J$, such that no vertex is returned with probability more than
$16/n$ (Lemma~\ref{lem:assignment}).

Let $A$ and $B$ be the sets of vertices of degree above a threshold
$T=n^{1-o(1)}$ in $P$ and in $Z$; there are only $n^{o(1)}$ of them. Draw a
random $A\times B$ matrix $M$ with Bernoulli($p$) entries. Each $u\in A$ is
mapped to a vertex $X_u$ of $Z$ compatible with the complement of row $u$,
and each $v\in B$ receives as preimage a vertex $Y_v$ of $P$ compatible with
column $v$. A conflict between $u$ and $Y_v$ would need $M_{uv}$ to be $0$
and $1$ at once. Because the choices are near uniform, the $X_u$ and $Y_v$
have small degrees, are distinct and pairwise nonadjacent, and no vertex
outside $A$ or $B$ sees more than $L$ of them (Lemma~\ref{lem:hubs}).

The rest is an embedding in stages. The few vertices adjacent to some $X_u$
or $Y_v$ are embedded first, using common nonneighbourhoods
(Section~\ref{sec:pre}); after that the vertices of $A\cup B$ impose no
constraint on what remains. Vertices of degree between $n^{1/8}$ and $T$ are
embedded greedily at random, with an exponential-moment bound controlling how
many assignments each remaining vertex loses (Lemma~\ref{lem:weight}). What
is left has maximum degree $n^{1/8}$ and sublinear lists of forbidden
assignments, and is completed by Hall's theorem and a switching argument
(Section~\ref{sec:medium}).

\paragraph{Families of witnesses.}
Conjectures~4.1 and~4.3 of \cite{fkw} concern witness sizes and whole
families of small minterms, and it is those that would improve the
randomized lower bounds for graph properties. Theorem~\ref{thm:main} is
about one fixed pair of graphs and does not bound witness sizes.
Section~\ref{sec:consequences} proves two results for families. The first
(Corollary~\ref{cor:families}) follows from Theorem~\ref{thm:main} by a
union bound and needs at most $\exp(\tfrac12n^{1-C_\gamma/\log\log n})$
isomorphism types in each family. The second
(Theorem~\ref{thm:cover}) allows any number of isomorphism types but
requires small vertex covers: if both families occur with probability at
least $\rho_0$ and their members have vertex covers of sizes at most $a$
and $b$, some two members pack once
$ab\log n\le n/(8+4\log(1/\rho_0))$. It holds at every density $p$, and its
proof is short and independent of Sections~\ref{sec:compat}
to~\ref{sec:medium}. A one-sided version
(Proposition~\ref{prop:onesided}) gives the lower bound
$R_\eps(f)=\Omega(n^2(1-p)^a/a)$ for a monotone graph property $f$ whose
witnesses in $G(n,p)$ typically have vertex covers of size at most $a$.
Neither family result reaches Conjecture~4.3 of \cite{fkw}, whose minterms
of size $o(n^2/\log n)$ may have linear vertex covers and many isomorphism
types.

\section{Preliminaries}\label{sec:prelim}

All logarithms are natural. For a graph $J$ and a set $U$ of its vertices,
$\Nb_J(U)$ is the union of the neighbourhoods of the vertices of $U$, and a
\emph{common nonneighbour} of $U$ is a vertex outside $U$ adjacent to no
vertex of $U$. A graph is \emph{$D$-degenerate} if each of its subgraphs has a
vertex of degree at most $D$; then every induced subgraph has a
\emph{degeneracy order}, an ordering of its vertices in which each vertex has
at most $D$ neighbours before it.

\paragraph{Parameters.}
Fix $\gamma\in(0,1/2]$ and put
\[
 \beta=\log\frac1{1-\gamma},\qquad K=1000\Bigl(1+\log\frac1\gamma\Bigr),
 \qquad C_\gamma=4K .
\]
For $n\ge16$ let
\[
 s=\frac{K\log n}{\log\log n},\qquad \xi=\frac s{20},\qquad
 L=\Bigl\lceil\frac{4\log n}{\log\log n}\Bigr\rceil,\qquad
 \alpha=\alpha_n=\exp(-ne^{-4s}).
\]
Thus $ne^{-4s}=n^{1-C_\gamma/\log\log n}$, in agreement with
Theorem~\ref{thm:main}. Since $s=o(\log n)$ and $s/\log\log n\to\infty$, the
following hold for all $n\ge n_0(\gamma)$, and we assume them throughout:
\begin{equation}\label{eq:std}
 \gamma^L\ge e^{-\xi/2},\qquad e^{\xi}\ge(\log n)^{10},\qquad
 e^{4s}\le n^{1/100}.
\end{equation}
For the first inequality, $L\log(1/\gamma)\le
5\log(1/\gamma)\log n/\log\log n\le K\log n/(40\log\log n)=\xi/2$.
``Sufficiently large $n$'' always means $n\ge n_0(\gamma)$ for a suitable
$n_0(\gamma)$, and all estimates are uniform in $p\in[\gamma,1-\gamma]$.

\paragraph{Two tail bounds.}
For a binomial random variable $X$ with mean $\lambda$ we use
\begin{equation}\label{eq:chernoff}
 \Prb[X\le\lambda/2]\le e^{-\lambda/8},\qquad
 \Prb[X\le2\lambda/3]\le e^{-\lambda/18}.
\end{equation}

\begin{lemma}\label{lem:adapted}
Consider a process of $m$ random choices made one after another, and events
$H_1,\dots,H_m$ such that $H_j$ is determined by the first $j$ choices and
has probability at most $\rho$ conditional on any outcome of the first $j-1$
choices. Then for every integer $k\ge1$ the probability that at least $k$ of
the events occur is at most $\binom mk\rho^k\le(em\rho/k)^k$.
\end{lemma}

\begin{proof}
For fixed indices $j_1<\dots<j_k$, conditioning successively gives
$\Prb[H_{j_1}\cap\dots\cap H_{j_k}]\le\rho^k$. Sum over the $\binom mk$ index
sets.
\end{proof}

\paragraph{Typical graphs.}

\begin{lemma}\label{lem:typical}
Let $n$ be sufficiently large, $q\in[\gamma,1-\gamma]$, and let $J$ be an
$n$-vertex graph with $\mu_q(J)\ge\alpha$. Then
\begin{enumerate}[label=\textup{(\roman*)}]
\item $|E(J)|\le(2/\beta)\,n\log n$;
\item $J$ is $D$-degenerate for some $D\le\sqrt n$;
\item every set of $r$ vertices of $J$ with $1\le r\le L$ has at least
$n\gamma^r/2\ge ne^{-\xi/2}/2$ common nonneighbours.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) A fixed bijection maps all edges of $J$ to edges of $G(n,q)$ with
probability $q^{|E(J)|}\le e^{-\beta|E(J)|}$, so
$\alpha\le n!\,e^{-\beta|E(J)|}$ and
$\beta|E(J)|\le\log n!+ne^{-4s}\le2n\log n$.

(ii) Let $d=\bigl\lceil(4/\beta)\log n+(2/\sqrt\beta)\sqrt{\log(1/\alpha)}
\bigr\rceil$. Suppose $J$ has a subgraph $H$ of minimum degree at least $d$,
with $v$ vertices. Then $v\ge d+1$ and $|E(H)|\ge dv/2$. There are at most
$n^v$ ways to place $V(H)$ in the vertex set of $G(n,q)$, so $G(n,q)$
contains a copy of $H$ with probability at most
\[
 n^vq^{dv/2}\le\exp\bigl(v(\log n-\beta d/2)\bigr)
 \le\exp(-\beta dv/4)<\exp(-\beta d^2/4)\le\alpha,
\]
using $\beta d/4\ge\log n$, then $v>d$, then
$d\ge(2/\sqrt\beta)\sqrt{\log(1/\alpha)}$. But a copy of $J$ contains a copy
of $H$, so this probability is at least $\mu_q(J)\ge\alpha$, a contradiction.
Hence every subgraph of $J$ has a vertex of degree less than $d$, and
$d\le(4/\beta)\log n+(2/\sqrt\beta)\sqrt n\,e^{-2s}+1\le\sqrt n$.

(iii) In $G(n,q)$, fix a set $S$ of $r$ vertices, $1\le r\le L$. The number of
its common nonneighbours is binomial with parameters $n-r$ and
$(1-q)^r\ge\gamma^r$, so its mean $\lambda$ satisfies
$\lambda\ge(n-L)\gamma^r\ge\tfrac34n\gamma^r$. By \eqref{eq:chernoff}, $S$
has fewer than $n\gamma^r/2\le2\lambda/3$ common nonneighbours with
probability at most $e^{-\lambda/18}\le\exp(-n\gamma^L/24)
\le\exp(-ne^{-\xi/2}/24)$. There are at most $n^{L+1}$ sets $S$, so the
probability that some set fails is at most
\[
 \exp\bigl((L+1)\log n-ne^{-\xi/2}/24\bigr)<\exp(-ne^{-4s})=\alpha
\]
for large $n$, because $e^{-\xi/2}=e^{-s/40}$ is much larger than $e^{-4s}$
and $ne^{-\xi/2}\ge n^{0.99}$. Since $\mu_q(J)\ge\alpha$, some graph $G$
satisfies the property for all $S$ and contains a copy of $J$ via a bijection
$\sigma\colon V(J)\to V(G)$. If $h$ is a common nonneighbour of $\sigma(S)$ in
$G$ then $\sigma^{-1}(h)$ is a common nonneighbour of $S$ in $J$, because
$\sigma$ maps edges to edges. So $J$ has the property too.
\end{proof}

\section{Compatible vertices with near-uniform distribution}\label{sec:compat}

Let $J$ be a graph and $B\subseteq V(J)$. A vector $V\in\{0,1\}^B$ and a
vertex $z\in V(J)\setminus B$ are \emph{compatible} if $V_y=1$ for every
neighbour $y$ of $z$ in $B$. The next lemma is stated for arbitrary
parameters; it does not use the choices of Section~\ref{sec:prelim}.

\begin{lemma}[Compatibility assignment]\label{lem:assignment}
Let $n\ge2$, $q\in(0,1)$ and $0<\alpha\le1$. Let $J$ be an $n$-vertex graph
with $\mu_q(J)\ge\alpha$, let $B\subseteq V(J)$ with $b=|B|\le n/2$, and let
$V\in\{0,1\}^B$ have independent Bernoulli$(q)$ entries. Then there is a
randomized rule that, given $V$, outputs either a vertex
$Z(V)\in V(J)\setminus B$ compatible with $V$ or a failure symbol, such that
\[
 \Prb[Z(V)=z]\le\frac{16}{n}\quad\text{for every }z\in V(J)\setminus B,
 \qquad
 \Prb[\text{failure}]\le\delta:=\frac{16\,(b\log n+\log(1/\alpha)+1)}{n}.
\]
\end{lemma}

\begin{proof}
If $\delta\ge1$ always output failure; so assume $\delta<1$. For
$U\subseteq V(J)\setminus B$ let $\theta_U$ be the probability that every
vertex compatible with $V$ lies in $U$ (this includes the case that no vertex
is compatible). We claim that
\begin{equation}\label{eq:theta}
 \theta_U\le\frac{16|U|}{n}+\delta\qquad\text{for every }U\subseteq
 V(J)\setminus B .
\end{equation}

Fix an injection $\iota$ of $B$ into the vertex set of $G(n,q)$ (the empty
map if $b=0$). For each of the $m=n-b$ host vertices $h$ outside $\iota(B)$
let $V^h\in\{0,1\}^B$ record the adjacencies of $h$ to $\iota(B)$, that is,
$V^h_y=1$ if and only if $h\iota(y)$ is an edge. These vectors involve
disjoint sets of potential edges, so they are independent copies of $V$.
Suppose a bijection $\sigma$ extends $\iota$ and maps edges of $J$ to edges.
For $h\notin\iota(B)$ the vertex $\sigma^{-1}(h)$ lies outside $B$ and is
compatible with $V^h$. So if every vertex compatible with $V^h$ lies in $U$,
then $\sigma^{-1}(h)\in U$; as $\sigma$ is a bijection, this happens for at
most $|U|$ host vertices. The number of such $h$ is binomial with parameters
$m$ and $\theta_U$. Hence
\[
 \Prb[\text{some bijection extending }\iota\text{ embeds }J]
 \le\Prb[\Bin(m,\theta_U)\le|U|].
\]
If \eqref{eq:theta} fails for $U$, then, since $m\ge n/2$, the mean
$\lambda=m\theta_U$ exceeds $8|U|+8(b\log n+\log(1/\alpha)+1)$. By
\eqref{eq:chernoff},
\[
 \Prb[\Bin(m,\theta_U)\le|U|]\le\Prb[\Bin(m,\theta_U)\le\lambda/2]
 \le e^{-\lambda/8}<\alpha\,n^{-b}.
\]
There are at most $n^b$ injections $\iota$ and every embedding of $J$ extends
one of them, so $\mu_q(J)<\alpha$, a contradiction. This proves
\eqref{eq:theta}.

Now consider the network with a source, one node for each vector
$v\in\{0,1\}^B$, one node for each vertex $z\in V(J)\setminus B$, and a sink.
The source sends an arc of capacity $\Prb[V=v]$ to $v$, each $v$ sends an arc
of infinite capacity to every $z$ compatible with it, and each $z$ sends an
arc of capacity $16/n$ to the sink. Take a cut of finite capacity, let $W$ be
the set of vector nodes on the source side and $U$ the set of vertices
compatible with at least one vector of $W$. All of $U$ is on the source side,
so the capacity is at least $\Prb[V\notin W]+16|U|/n$. If $V\in W$ then every
vertex compatible with $V$ is in $U$, so
$\Prb[V\in W]\le\theta_U\le16|U|/n+\delta$ by \eqref{eq:theta}, and the
capacity is at least $1-\delta$. By the max-flow/min-cut theorem there is a
flow $f$ of value at least $1-\delta$. Given $V=v$, output $z$ with
probability $f(v,z)/\Prb[V=v]$ and fail with the remaining probability. The
output is compatible with $v$, the probability of output $z$ is
$\sum_vf(v,z)\le16/n$, and the failure probability is one minus the value of
the flow.
\end{proof}

\section{Placing the high-degree vertices}\label{sec:hubs}

From now on $n$ is sufficiently large, $p\in[\gamma,1-\gamma]$, and $P,Z$ are
$n$-vertex graphs with $\mu_p(P)\ge\alpha$ and $\mu_{1-p}(Z)\ge\alpha$.
Lemma~\ref{lem:typical} applies to $P$ (with $q=p$) and to $Z$ (with
$q=1-p$). We build the bijection $\phi$ in stages, keeping it
\emph{conflict-free}, where a \emph{conflict} is an edge $xx'$ of $P$ with
$\phi(x)\phi(x')\in E(Z)$. We call the vertices of $Z$ \emph{labels}.

\paragraph{The threshold.}
Call $T$ \emph{dyadic} if it is a power of two. The interval
$[ne^{-2s},ne^{-s}]$ contains at least $s$ dyadic numbers. For each of them
let $A_T$ and $B_T$ be the sets of vertices of degree greater than $T$ in $P$
and in $Z$. For a vertex of degree $d$, the dyadic numbers below $d$ sum to
less than $2d$, so by Lemma~\ref{lem:typical}(i)
\[
 \sum_TT\bigl(|A_T|+|B_T|\bigr)\le4\bigl(|E(P)|+|E(Z)|\bigr)
 \le\frac{16}{\beta}\,n\log n .
\]
Hence for some dyadic $T\in[ne^{-2s},ne^{-s}]$, which we fix, the sets
$A=A_T$, $B=B_T$ and their sizes $a,b$ satisfy
\begin{equation}\label{eq:threshold}
 T(a+b)\le c_0\,n\log\log n,\qquad c_0=\frac{16}{\beta K},
 \qquad\text{and so}\qquad a+b\le c_0e^{2s}\log\log n\le e^{3s}.
\end{equation}
We call the vertices of $A$ and $B$ \emph{hubs}.

\paragraph{Complementary patterns.}
Let $M\in\{0,1\}^{A\times B}$ have independent Bernoulli$(p)$ entries.

For $u\in A$, the vector $(1-M_{uv})_{v\in B}$ has independent
Bernoulli$(1-p)$ entries. Apply Lemma~\ref{lem:assignment} to $Z$, the set
$B$ and this vector, with density $1-p$. The outcome is a label
$X_u\in V(Z)\setminus B$ or failure, and if it is a label then
\begin{equation}\label{eq:Xcompat}
 X_uv\in E(Z)\ \Longrightarrow\ M_{uv}=0\qquad(v\in B).
\end{equation}
For $v\in B$, apply Lemma~\ref{lem:assignment} to $P$, the set $A$ and the
column $(M_{uv})_{u\in A}$, with density $p$. The outcome is a vertex
$Y_v\in V(P)\setminus A$ or failure, and if it is a vertex then
\begin{equation}\label{eq:Ycompat}
 uY_v\in E(P)\ \Longrightarrow\ M_{uv}=1\qquad(u\in A).
\end{equation}
Each application uses its own fresh randomness. Since the rows of $M$ are
independent, the $X_u$ $(u\in A)$ are independent; likewise the $Y_v$
$(v\in B)$ are independent. The two families need not be independent of each
other, and we never use that they are.

\begin{lemma}\label{lem:hubs}
With positive probability none of the choices fails and
\begin{enumerate}[label=\textup{(\alph*)}]
\item the $X_u$ are distinct and $X=\{X_u:u\in A\}$ is an independent set of
$Z$; the $Y_v$ are distinct and $Y=\{Y_v:v\in B\}$ is an independent set of
$P$;
\item $\sum_{u\in A}\deg_Z(X_u)+\sum_{v\in B}\deg_P(Y_v)\le(n/T)e^{\xi}$;
\item every vertex of $P$ outside $A$ has at most $L$ neighbours in $Y$, and
every label outside $B$ has at most $L$ neighbours in $X$.
\end{enumerate}
\end{lemma}

\begin{proof}
We show that each requirement fails with probability $o(1)$. In the counts
below a failed choice contributes nothing.

\emph{Failures.} By Lemma~\ref{lem:assignment}, \eqref{eq:threshold} and
\eqref{eq:std}, the expected number of failures is at most
\[
 (a+b)\cdot\frac{16\bigl((a+b)\log n+ne^{-4s}+1\bigr)}{n}
 \le\frac{16e^{6s}\log n}{n}+16e^{-s}+\frac{16e^{3s}}{n}=o(1).
\]

\emph{Collisions and edges.} For $u\ne u'$ in $A$, independence and the
bound $16/n$ on point probabilities give
\[
 \Prb[X_u=X_{u'}]\le n\Bigl(\frac{16}{n}\Bigr)^2,\qquad
 \Prb[X_uX_{u'}\in E(Z)]\le2|E(Z)|\Bigl(\frac{16}{n}\Bigr)^2
 \le\frac{1024\log n}{\beta n},
\]
the second because the event is the union over ordered pairs $(z,z')$ with
$zz'\in E(Z)$ of the events $\{X_u=z,\ X_{u'}=z'\}$. Summing over fewer than
$a^2\le e^{6s}$ pairs, and doing the same for the $Y_v$ in $P$, the expected
number of collisions and of edges inside $X$ or inside $Y$ is $o(1)$.

\emph{Degrees.} For each $u$,
$\E[\deg_Z(X_u)]\le\sum_z(16/n)\deg_Z(z)\le(64/\beta)\log n$, and similarly
for $Y_v$. By \eqref{eq:threshold} the expectation of the sum in (b) is at
most $(64/\beta)(a+b)\log n\le(64c_0/\beta)(n/T)\log n\log\log n$, and by
Markov's inequality and \eqref{eq:std} the sum exceeds $(n/T)e^\xi$ with
probability $O(\log n\log\log n\,e^{-\xi})=o(1)$.

\emph{Hits.} Let $x\in V(P)\setminus A$, so $\deg_P(x)\le T$. Each $Y_v$ lies
in $\Nb_P(x)$ with probability at most $16T/n$, independently over $v$. By
Lemma~\ref{lem:adapted} and \eqref{eq:threshold}, more than $L$ of them do
with probability at most
\[
 \Bigl(\frac{16e\,bT}{n(L+1)}\Bigr)^{L+1}
 \le\Bigl(\frac{16e\,c_0\log\log n}{L}\Bigr)^{L+1}\le n^{-3},
\]
because $L\ge4\log n/\log\log n$ and so
$(L+1)\log\bigl(L/(16ec_0\log\log n)\bigr)\ge(4-o(1))\log n$. The same bound
holds for a label outside $B$ and the $X_u$. A union bound over at most $2n$
vertices and labels finishes the proof.
\end{proof}

Fix an outcome as in Lemma~\ref{lem:hubs} and define
\begin{equation}\label{eq:partial}
 \phi(u)=X_u\quad(u\in A),\qquad\phi(Y_v)=v\quad(v\in B).
\end{equation}
The domains $A$ and $Y$ are disjoint, as are the ranges $X$ and $B$, and
$\phi$ is injective by (a). It is conflict-free: an edge inside $A$ is mapped
into the independent set $X$; there is no edge inside $Y$; and if
$uY_v\in E(P)$ and $X_uv\in E(Z)$ for some $u\in A$, $v\in B$, then
\eqref{eq:Ycompat} and \eqref{eq:Xcompat} give $M_{uv}=1$ and $M_{uv}=0$.

\section{The neighbourhoods of the hub images}\label{sec:pre}

A vertex of $P$ is \emph{free} if $\phi$ is not yet defined on it, and a
label is \emph{free} if it is not yet in the range of $\phi$; otherwise they
are \emph{fixed}. Let
\[
 E_P=\Nb_P(Y)\setminus(A\cup Y),\qquad E_Z=\Nb_Z(X)\setminus(B\cup X),
 \qquad m_0=(n/T)e^{\xi}.
\]
By Lemma~\ref{lem:hubs}(b) and \eqref{eq:std},
$|E_P|,|E_Z|\le m_0\le e^{2s+\xi}\le n^{1/100}$. A free vertex outside $E_P$
has no neighbour in $Y$, and a free label outside $E_Z$ has no neighbour in
$X$. So once $E_P$ and $E_Z$ are embedded, the hubs constrain the remaining
vertices only through $\Nb_Z(X)$ and $\Nb_P(Y)$, which by then are entirely
fixed.

Call a vertex or label \emph{low} if its degree is at most $n^{1/8}$. By
Lemma~\ref{lem:typical}(i), each graph has at most
$(4/\beta)n^{7/8}\log n$ vertices that are not low.

\paragraph{Stage 1: embedding $E_P$.}
Process the vertices of $E_P$ in a degeneracy order of $P[E_P]$. When
$x\in E_P$ is processed, let $S_x\subseteq B$ be the set of images of the
neighbours of $x$ in $Y$; by Lemma~\ref{lem:hubs}(c), $1\le|S_x|\le L$. Let
$\mathcal C(x)$ be the set of labels $\ell$ such that
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\ell$ is a common nonneighbour of $S_x$ in $Z$;
\item $\ell$ is free, low and not in $E_Z$;
\item $\ell$ is not adjacent in $Z$ to the image of any neighbour of $x$ that
comes before $x$ in the order.
\end{enumerate}
Choose $\phi(x)$ uniformly at random from $\mathcal C(x)$.

\emph{No conflict arises.} The fixed neighbours of $x$ lie in $A$, in $Y$, or
among the earlier vertices of $E_P$. A label as in (2) is outside
$B\cup X\cup E_Z\supseteq\Nb_Z(X)$, which takes care of the neighbours in
$A$; (1) takes care of those in $Y$ and (3) of the earlier ones in $E_P$.

\emph{There are many candidates.} By Lemma~\ref{lem:typical}(iii), at least
$ne^{-\xi/2}/2$ labels satisfy (1). At most $a+b+m_0$ labels are fixed, at
most $(4/\beta)n^{7/8}\log n$ are not low, at most $m_0$ are in $E_Z$, and
(3) excludes at most $\sqrt n\cdot n^{1/8}$ labels, since $x$ has at most
$\sqrt n$ earlier neighbours and their images are low. By \eqref{eq:std},
\begin{equation}\label{eq:pool}
 |\mathcal C(x)|\ge\tfrac12ne^{-\xi/2}-n^{9/10}\ge ne^{-\xi}.
\end{equation}

\emph{Few images land in any neighbourhood.} Fix a label $y\notin B$, so
$|\Nb_Z(y)|\le T$. Each choice lands in $\Nb_Z(y)$ with probability at most
$\rho=Te^{\xi}/n$, whatever the earlier choices were, and there are at most
$m_0$ choices, so $m_0\rho\le e^{2\xi}$. By Lemma~\ref{lem:adapted} with
$k=\lceil e^{3\xi}\rceil$, at least $k$ choices land in $\Nb_Z(y)$ with
probability at most $(e\cdot e^{2\xi}/k)^k\le e^{-k}\le n^{-3}$, by
\eqref{eq:std}. A union bound over $y$ shows that we can fix an outcome of
Stage~1 with
\begin{equation}\label{eq:forward-rare}
 |\Nb_Z(y)\cap\phi(E_P)|\le e^{3\xi}\qquad\text{for every label }y\notin B.
\end{equation}

\paragraph{Stage 2: embedding $E_Z$.}
Now process the labels of $E_Z$ in a degeneracy order of $Z[E_Z]$ and choose
a preimage for each. Note that $E_Z$ is disjoint from $\phi(E_P)$ by (2).
When $y\in E_Z$ is processed, let $S_y\subseteq A$ be the set of preimages of
the neighbours of $y$ in $X$; since $y\notin B$, $1\le|S_y|\le L$. Let
$\mathcal C'(y)$ be the set of vertices $w$ of $P$ such that
\begin{enumerate}[label=\textup{(\arabic*$'$)}]
\item $w$ is a common nonneighbour of $S_y$ in $P$;
\item $w$ is free and low;
\item $w$ is not adjacent in $P$ to the preimage of any label in
$\Nb_Z(y)\cap\phi(E_P)$;
\item $w$ is not adjacent in $P$ to the preimage of any neighbour of $y$ that
comes before $y$ in the order.
\end{enumerate}
Choose $\phi^{-1}(y)$ uniformly at random from $\mathcal C'(y)$.

\emph{No conflict arises.} The fixed neighbours of $y$ lie in $X$, in $B$, in
$\phi(E_P)$, or among the earlier labels of $E_Z$. A free vertex is outside
$A\cup Y\cup E_P\supseteq\Nb_P(Y)$, so it has no neighbour among the
preimages $Y$ of $B$; (1$'$), (3$'$) and (4$'$) take care of the other three
kinds.

\emph{There are many candidates.} At least $ne^{-\xi/2}/2$ vertices satisfy
(1$'$). At most $a+b+2m_0$ vertices are fixed and at most
$(4/\beta)n^{7/8}\log n$ are not low. By \eqref{eq:forward-rare}, (3$'$)
involves at most $e^{3\xi}$ preimages; they lie in $E_P$, hence outside $A$,
and have degree at most $T\le ne^{-20\xi}$, so (3$'$) excludes at most
$e^{3\xi}T\le ne^{-17\xi}$ vertices. Finally (4$'$) excludes at most
$\sqrt n\cdot n^{1/8}$. As in \eqref{eq:pool},
$|\mathcal C'(y)|\ge\tfrac12ne^{-\xi/2}-ne^{-17\xi}-n^{9/10}\ge ne^{-\xi}$.

\emph{Few preimages land in any neighbourhood.} For a vertex $x\notin A$ we
have $|\Nb_P(x)|\le T$, and the argument used for \eqref{eq:forward-rare}
shows that we can fix an outcome of Stage~2 with
\begin{equation}\label{eq:reverse-rare}
 |\Nb_P(x)\cap\phi^{-1}(E_Z)|\le e^{3\xi}\qquad\text{for every vertex }
 x\notin A.
\end{equation}

\paragraph{Forbidden pairs.}
At any later moment, for a free vertex $x$ and a free label $y$, call the
pair $(x,y)$ \emph{forbidden} if setting $\phi(x)=y$ would create a conflict
with a fixed vertex, that is, if $x$ has a fixed neighbour $x'$ with
$\phi(x')y\in E(Z)$. Let $R(x)$ be the set of free labels $y$ with $(x,y)$
forbidden, and $C(y)$ the set of free vertices $x$ with $(x,y)$ forbidden.

\begin{lemma}\label{lem:lists}
After Stage~2, every free vertex and every free label has degree at most
$T$, and $|R(x)|,|C(y)|\le n^{1/4}+ne^{-17\xi}$ for every free vertex $x$ and
every free label $y$.
\end{lemma}

\begin{proof}
Free vertices are outside $A$ and free labels outside $B$, which gives the
degree bound.

Let $x$ be free. It has no neighbour in $Y$, since $\Nb_P(Y)\subseteq A\cup
Y\cup E_P$ is fixed. Its neighbours in $A$ have images in $X$, and no free
label is adjacent to $X$, since $\Nb_Z(X)\subseteq B\cup X\cup E_Z$ is fixed;
so they forbid nothing. Its neighbours in $E_P$ have low images, which
together forbid at most $m_0n^{1/8}\le n^{1/4}$ labels. Its remaining fixed
neighbours are in $\phi^{-1}(E_Z)$; by \eqref{eq:reverse-rare} there are at
most $e^{3\xi}$ of them, and their images lie in $E_Z$, outside $B$, so each
forbids at most $T$ labels, in total at most $e^{3\xi}T\le ne^{-17\xi}$.

Let $y$ be free. It has no neighbour in $X$. Its neighbours in $B$ have
preimages in $Y$, and no free vertex is adjacent to $Y$. Its neighbours in
$E_Z$ have low preimages, which forbid at most $m_0n^{1/8}\le n^{1/4}$
vertices. By \eqref{eq:forward-rare} it has at most $e^{3\xi}$ neighbours in
$\phi(E_P)$; their preimages lie outside $A$ and each forbids at most $T$
vertices.
\end{proof}

\section{Medium degrees and completion}\label{sec:medium}

\begin{lemma}[Weighted exposure]\label{lem:weight}
Let $x_1,\dots,x_k$ be distinct vertices of $P$ of degree at most $T$, listed
in an order fixed in advance. Suppose they are embedded one at a time, the
image of $x_i$ being chosen uniformly at random from a set of at least $n/2$
labels that may depend on the earlier choices. Then with probability at least
$1-1/n$, every label $y$ with $\deg_Z(y)\le T$ satisfies
\[
 \sum_{i\,:\,\phi(x_i)\in\Nb_Z(y)}\deg_P(x_i)\le ne^{-s/2}.
\]
The same holds with the roles of $P$ and $Z$ exchanged.
\end{lemma}

\begin{proof}
Fix $y$, write $w_i=\deg_P(x_i)\le T$, and let $I_i$ indicate that
$\phi(x_i)\in\Nb_Z(y)$. The weights are not random, because the order is
fixed in advance. Whatever the earlier choices, $I_i=1$ with probability at
most $2T/n$, and by convexity $e^{w_i/T}-1\le(e-1)w_i/T$, so the conditional
expectation of $\exp(w_iI_i/T)$ is at most
$1+2(e-1)w_i/n\le\exp(2(e-1)w_i/n)$. Multiplying these bounds and using
$\sum_iw_i\le2|E(P)|\le(4/\beta)n\log n$,
\[
 \E\exp\Bigl(\frac1T\sum_iw_iI_i\Bigr)\le n^{8(e-1)/\beta}.
\]
By Markov's inequality, $T\le ne^{-s}$ and \eqref{eq:std}, the sum exceeds
$ne^{-s/2}$ with probability at most
$n^{8(e-1)/\beta}\exp(-e^{s/2})\le n^{-2}$. Take a union bound over $y$.
\end{proof}

Put $\Phi=ne^{-s/4}$. By \eqref{eq:std}, $\Phi\le n/10$ and
$2n^{1/4}+ne^{-17\xi}+ne^{-s/2}\le\Phi$. We maintain that all lists $R(x)$ and
$C(y)$ have size at most $\Phi$; this holds after Stage~2 by
Lemma~\ref{lem:lists}.

\paragraph{Stage 3: the remaining vertices of $P$ that are not low.}
List the free vertices of $P$ that are not low in a degeneracy order of the
graph they induce. Each is embedded into a label chosen uniformly among the
free low labels that are not in its list $R(\cdot)$ as it stood at the start
of the stage and are not adjacent to the image of an earlier neighbour in the
list. This keeps $\phi$ conflict-free. The excluded labels number at most
$n^{9/10}$ (fixed or not low), $\Phi$ (forbidden) and $\sqrt n\cdot n^{1/8}$
(earlier neighbours, whose images are low), so each choice is from at least
$n/2$ labels. By Lemma~\ref{lem:weight} we can fix an outcome in which the
conclusion of that lemma holds.

After the stage every free vertex of $P$ is low. Consider the lists. For a
free vertex $x$, the new forbidden labels are neighbours of the images of the
neighbours of $x$ embedded in this stage; $x$ is low and these images are
low, so there are at most $n^{1/4}$ of them. For a free label $y$, the new
forbidden vertices are neighbours of vertices embedded in this stage into
$\Nb_Z(y)$; their number is at most the sum of the degrees of those vertices,
which is at most $ne^{-s/2}$ by the lemma, as $\deg_Z(y)\le T$.

\paragraph{Stage 4: the remaining labels that are not low.}
Do the same with the roles exchanged: list the free labels that are not low
in a degeneracy order of the graph they induce in $Z$, and give each a
preimage chosen uniformly among the free (hence low) vertices $w$ with
$w\notin C(\cdot)$ at the start of the stage and $w$ not adjacent to the
preimage of an earlier neighbour in the list. Again each choice is from at
least $n/2$ vertices, $\phi$ stays conflict-free, and by the second half of
Lemma~\ref{lem:weight} we can fix an outcome in which each list $R(x)$ of a
free vertex grows by at most $ne^{-s/2}$, while each list $C(y)$ of a free
(now low) label grows by at most $n^{1/4}$.

After Stage~4 all free vertices and labels are low, and
\begin{equation}\label{eq:final-lists}
 |R(x)|,\ |C(y)|\le2n^{1/4}+ne^{-17\xi}+ne^{-s/2}\le\Phi\le n/10 .
\end{equation}
The number of fixed vertices is at most
$a+b+2m_0+(8/\beta)n^{7/8}\log n\le n^{9/10}$, so the number $m$ of free
vertices, which equals the number of free labels, is at least $n-n^{9/10}$.

\paragraph{Stage 5: completion.}
Let $F_P$ and $F_Z$ be the sets of free vertices and labels. In the bipartite
graph on $F_P\cup F_Z$ in which $x$ is joined to $y$ when $(x,y)$ is not
forbidden, every vertex has degree at least $m-\Phi>m/2$, so Hall's condition
holds and there is a perfect matching. Thus $\phi$ extends to a bijection
that uses no forbidden pair. Among all such extensions choose one, again
called $\phi$, with the fewest conflicts. Since no forbidden pair is used and
the fixed part is conflict-free, every conflict is an edge of $P[F_P]$.

Suppose there is a conflict $uv$. We look for a vertex $x\in F_P$ such that
\begin{enumerate}[label=\textup{(S\arabic*)}]
\item $x\ne u$ and $x$ is not adjacent to $u$;
\item $\phi(x)\notin R(u)$ and $x\notin C(\phi(u))$;
\item $\phi(x)$ is not adjacent in $Z$ to $\phi(w)$ for any neighbour
$w\in F_P$ of $u$;
\item $x$ is not adjacent in $P$ to any $w\in F_P$ with
$\phi(w)\phi(u)\in E(Z)$.
\end{enumerate}
Condition (S1) excludes at most $n^{1/8}+1$ vertices and (S2) at most
$2\Phi$. In (S3), $u$ has at most $n^{1/8}$ free neighbours and each of their
images has at most $n^{1/8}$ neighbours, so at most $n^{1/4}$ vertices are
excluded; the same count applies to (S4), since $\phi(u)$ has at most
$n^{1/8}$ neighbours and each of their preimages has at most $n^{1/8}$
neighbours. As $2\Phi+2n^{1/4}+n^{1/8}+1<m$, such an $x$ exists.

Let $\phi'$ agree with $\phi$ except that $\phi'(u)=\phi(x)$ and
$\phi'(x)=\phi(u)$. By (S2), $\phi'$ uses no forbidden pair. An edge $uw$ of
$P[F_P]$ has $w\ne x$ by (S1), so $\phi'(w)=\phi(w)$, and by (S3) it is not a
conflict for $\phi'$; in particular $uv$ is not. An edge $xw$ of $P[F_P]$ has
$w\ne u$ by (S1), so $\phi'(w)=\phi(w)$, and by (S4) it is not a conflict for
$\phi'$. All other edges have the same image under $\phi$ and $\phi'$. So
$\phi'$ has fewer conflicts than $\phi$, contradicting the choice of $\phi$.

Hence $\phi$ has no conflict at all, and it packs $P$ and $Z$. This proves
Theorem~\ref{thm:main}.

\begin{proof}[Proof of Corollary~\ref{cor:eta}]
For large $n$ we have $C_\gamma/\log\log n<\eta$, so
$\exp(-n^{1-\eta})\ge\alpha_n$ and Theorem~\ref{thm:main} applies. For
Conjecture~\ref{conj:fkw} take $\gamma=p=1/2$ and note that a constant
$\alpha>0$ exceeds $\exp(-n^{1/2})$ for large $n$.
\end{proof}

\section{Families of witnesses}\label{sec:consequences}

A \emph{family} is a set of graphs on the vertex set $[n]$ that is closed
under relabeling. For a family $\mathcal F$ and $q\in[0,1]$ let
$\mu_q(\mathcal F)$ be the probability that $G(n,q)$ has a subgraph in
$\mathcal F$, that is, contains a copy of some member of $\mathcal F$. Two
families \emph{pack} if some member of one packs with some member of the
other. We write $\tau(J)$ for the vertex cover number of $J$, the least size
of a set of vertices that meets every edge.

\subsection{Few isomorphism types}

\begin{corollary}\label{cor:families}
Fix $\gamma\in(0,1/2]$ and $\rho>0$, and let $C_\gamma$ be as in
Theorem~\ref{thm:main}. Let $p\in[\gamma,1-\gamma]$, and let
$\mathcal P,\mathcal Z$ be families with $\mu_p(\mathcal P)\ge\rho$ and
$\mu_{1-p}(\mathcal Z)\ge\rho$, each with at most
$\exp\bigl(\tfrac12n^{1-C_\gamma/\log\log n}\bigr)$ isomorphism types. Then,
for all sufficiently large $n$, $\mathcal P$ and $\mathcal Z$ pack.
\end{corollary}

\begin{proof}
By the union bound over isomorphism types, some $P\in\mathcal P$ has
\[
 \mu_p(P)\ge\rho\exp\bigl(-\tfrac12n^{1-C_\gamma/\log\log n}\bigr)\ge\alpha_n
\]
for large $n$, because $\rho\ge\exp(-\tfrac12n^{1-C_\gamma/\log\log n})$
eventually. The same holds for some $Z\in\mathcal Z$ at density $1-p$. Apply
Theorem~\ref{thm:main}.
\end{proof}

\subsection{Small vertex covers}

The next theorem puts no restriction on the number of isomorphism types and
no lower bound on the appearance probability of any single member; instead
every member must have a small vertex cover. This regime is not covered by
Corollary~\ref{cor:families}: for $4\log_2n\le a\le n/2$, the graphs on
$[n]$ all of whose edges meet $\{1,\dots,a\}$ fall into at least
$2^{a(n-a)}/n!\ge2^{an/4}$ isomorphism types. The theorem holds at every
density and for every $n$.

For $S\subseteq[n]$ let $\Pi_S$ be the set of pairs $\{x,y\}\subseteq[n]$
that meet $S$.

\begin{theorem}\label{thm:cover}
Let $p\in[0,1]$, and let $a,b\ge1$ be integers with $a+b\le n$. Let
$\mathcal P$ and $\mathcal Z$ be families with $\tau(P)\le a$ for every
$P\in\mathcal P$ and $\tau(Z)\le b$ for every $Z\in\mathcal Z$. Put
\[
 \rho=\mu_p(\mathcal P),\qquad\sigma=\mu_{1-p}(\mathcal Z),\qquad
 k=\Bigl\lfloor\frac{n-a}b\Bigr\rfloor,\qquad
 \ell=\Bigl\lfloor\frac{n-b}a\Bigr\rfloor .
\]
If $\mathcal P$ and $\mathcal Z$ do not pack, then
\begin{equation}\label{eq:cover}
 \Bigl(\rho\Big/\tbinom na\Bigr)^{1/k}
 +\Bigl(\sigma\Big/\tbinom nb\Bigr)^{1/\ell}\le1 .
\end{equation}
\end{theorem}

\begin{proof}
Identify a graph on $[n]$ with its edge set. For an $a$-set $A\subseteq[n]$
let $E_A$ be the event that $G(n,p)$ has a subgraph in $\mathcal P$ all of
whose edges lie in $\Pi_A$. It is determined by the pairs in $\Pi_A$ and is
increasing. By invariance its probability $\alpha$ does not depend on $A$.
If $G(n,p)$ has a subgraph $J\in\mathcal P$, pad a minimum vertex cover of $J$
to an $a$-set $A$; every edge of $J$ meets $A$, so $E_A$ holds. Hence
$\rho\le\binom na\alpha$. In the same way, for a $b$-set $B$ let $F_B$ be the
event that $G(n,1-p)$ has a subgraph in $\mathcal Z$ with all edges in
$\Pi_B$; its probability $\beta$ satisfies $\sigma\le\binom nb\beta$.

Now let $A$ and $B$ be disjoint sets of sizes $a$ and $b$, and let
$\Lambda=\Pi_A\cap\Pi_B$, which is the set of the $ab$ pairs with one end in
$A$ and one in $B$. For $M\in\{0,1\}^\Lambda$ let $g_{A,B}(M)=1$ if $E_A$
holds for the graph whose pairs in $\Lambda$ are given by $M$ and which
contains every pair of $\Pi_A\setminus\Lambda$; since $E_A$ is increasing,
this says that $E_A$ holds for some graph agreeing with $M$ on $\Lambda$.
Define $h_{A,B}(M)$ in the same way from $F_B$, with every pair of
$\Pi_B\setminus\Lambda$ present. We claim that
\begin{equation}\label{eq:dualfeas}
 g_{A,B}(M)+h_{A,B}(\mathbf 1-M)\le1\qquad\text{for every }M .
\end{equation}
Otherwise there are $P'\in\mathcal P$ with $P'\subseteq\Pi_A$ and
$P'\cap\Lambda\subseteq\{e:M_e=1\}$, and $Z'\in\mathcal Z$ with
$Z'\subseteq\Pi_B$ and $Z'\cap\Lambda\subseteq\{e:M_e=0\}$. A common edge
of $P'$ and $Z'$ would lie in $\Pi_A\cap\Pi_B=\Lambda$, where the two
conditions exclude each other. So $P'$ and $Z'$ are edge-disjoint, and the
identity map packs them, contrary to assumption.

Let $u$ be the probability that $g_{A,B}(M)=1$ when $M$ has independent
Bernoulli$(p)$ entries, and $v$ the probability that $h_{A,B}(M')=1$ when
$M'$ has independent Bernoulli$(1-p)$ entries. By invariance $u$ and $v$ do
not depend on the disjoint pair $(A,B)$. Taking $M'=\mathbf 1-M$ in
\eqref{eq:dualfeas} and averaging gives $u+v\le1$.

Fix an $a$-set $A$ and choose disjoint $b$-sets $B_1,\dots,B_k$ in
$[n]\setminus A$. If $E_A$ holds for $G(n,p)$, then $g_{A,B_i}=1$ on the
restriction of $G(n,p)$ to $\Lambda_i=\Pi_A\cap\Pi_{B_i}$, for every $i$. The
sets $\Lambda_i$ are pairwise disjoint, so these $k$ events are independent
and $\alpha\le u^k$. Symmetrically, fixing a $b$-set $B$ and disjoint $a$-sets
$A_1,\dots,A_\ell$ in $[n]\setminus B$ gives $\beta\le v^\ell$. Therefore
\[
 \Bigl(\rho\Big/\tbinom na\Bigr)^{1/k}+\Bigl(\sigma\Big/\tbinom nb\Bigr)^{1/\ell}
 \le\alpha^{1/k}+\beta^{1/\ell}\le u+v\le1 .\qedhere
\]
\end{proof}

\begin{remark}\label{rem:stars}
Apart from the union bound $\rho\le\binom na\alpha$, the proof loses
nothing. Let $\mathcal P=\mathcal Z$ be the family of spanning stars, so
$a=b=1$. Two spanning stars never pack: if the centre of the first is mapped
to $x$ and the centre of the second is $z$, the edge from the first centre
to the preimage of $z$ is mapped onto an edge of the second star (or, when
$x=z$, every edge is). Here $\alpha=p^{n-1}$, $\beta=(1-p)^{n-1}$, $u=p$,
$v=1-p$ and $k=\ell=n-1$, so $\alpha^{1/k}+\beta^{1/\ell}=u+v=1$. The example
also shows that the probability hypothesis in
Corollary~\ref{cor:cover} cannot be dropped, even when $a=b=1$.
\end{remark}

\begin{corollary}\label{cor:cover}
In the setting of Theorem~\ref{thm:cover}, $\mathcal P$ and $\mathcal Z$ pack
if
\begin{equation}\label{eq:cover-logs}
 b\Bigl(a\log\frac{en}a+\log\frac1\rho\Bigr)<(\log2)(n-a-b)
 \quad\text{and}\quad
 a\Bigl(b\log\frac{en}b+\log\frac1\sigma\Bigr)<(\log2)(n-a-b).
\end{equation}
In particular, if $n\ge3$, $\rho,\sigma\ge\rho_0>0$ and
\[
 ab\log n\le\frac{n}{8+4\log(1/\rho_0)},
\]
then $\mathcal P$ and $\mathcal Z$ pack.
\end{corollary}

\begin{proof}
Suppose \eqref{eq:cover-logs} holds; then $a+b<n$. Since
$k>(n-a)/b-1=(n-a-b)/b$ and $\binom na\le(en/a)^a$,
\[
 \Bigl(\rho\Big/\tbinom na\Bigr)^{1/k}
 \ge\exp\Bigl(-\frac1k\Bigl(a\log\frac{en}a+\log\frac1\rho\Bigr)\Bigr)
 >\exp\Bigl(-\frac{b\bigl(a\log(en/a)+\log(1/\rho)\bigr)}{n-a-b}\Bigr)
 >\frac12 ,
\]
and likewise the second term of \eqref{eq:cover} exceeds $1/2$. So
\eqref{eq:cover} fails and the families pack.

For the second statement put $c=1/(8+4\log(1/\rho_0))\le1/8$. As $a,b\ge1$
and $\log n\ge1$, we have $a,b\le cn$ and $n-a-b\ge\frac34n$. Using
$a\log(en/a)\le a(1+\log n)\le2a\log n$,
\[
 b\Bigl(a\log\frac{en}a+\log\frac1\rho\Bigr)
 \le2ab\log n+b\log\frac1{\rho_0}
 \le cn\Bigl(2+\log\frac1{\rho_0}\Bigr)=\frac n4
 <(\log2)\cdot\frac34n ,
\]
and the same holds with $a$ and $b$ exchanged. Now apply the first
statement.
\end{proof}

In particular two families whose members have vertex covers of size at most
$\sqrt{cn/\log n}$ and which occur with probability at least $\rho_0$ always
pack. Condition~\eqref{eq:cover-logs} also allows vanishing probabilities:
it suffices that $ab\log n$, $b\log(1/\rho)$ and $a\log(1/\sigma)$ are all
at most a small constant times $n$.

\begin{remark}\label{rem:hyper}
Theorem~\ref{thm:cover} extends to $r$-uniform hypergraphs for fixed $r\ge2$,
with the exponents $1/k$ and $1/\ell$ in \eqref{eq:cover} replaced by
$(r-1)/k$ and $(r-1)/\ell$. Here $\Pi_S$ is the set of $r$-sets meeting $S$
and a vertex cover meets every edge. The proof is the same except that the
sets $\Lambda_i=\Pi_A\cap\Pi_{B_i}$ are no longer disjoint. An $r$-set in
$\Lambda_i$ meets $A$, so it meets at most $r-1$ of the disjoint sets $B_i$
and lies in at most $r-1$ of the $\Lambda_i$. Finner's inequality
\cite{finner} (for independent coordinates and events $H_i$ each determined
by a set of coordinates, no coordinate lying in more than $d$ of the sets,
$\Prb[\bigcap_iH_i]\le\prod_i\Prb[H_i]^{1/d}$) then gives
$\alpha\le u^{k/(r-1)}$, and similarly $\beta\le v^{\ell/(r-1)}$.
\end{remark}

\subsection{One small-cover witness}

If only one side has small vertex covers, a single typical graph on that
side already packs with every graph that has somewhat fewer than $n^2$
edges. The argument is a variant of the packing lemma in Section~3 of
\cite{fkw}.

\begin{lemma}\label{lem:isolates}
Let $P$ and $Z$ be $n$-vertex graphs. Suppose $\tau(P)\le a$ with
$1\le a\le n/4$, that $P$ has at least $s\ge1$ isolated vertices, and that
$|E(Z)|\le ns/(32a)$. Then $P$ and $Z$ pack.
\end{lemma}

\begin{proof}
If $P$ has no edges there is nothing to prove. Otherwise let $A$ be a
minimum vertex cover of $P$; it contains no isolated vertex and
$a'=|A|\le a$. Write $m=|E(Z)|$. Fewer than $n/2$ labels have degree more
than $4m/n$, so more than $n/2$ labels are \emph{light}. Choose an
independent set $X$ of $a'$ light labels greedily; each choice rules out
itself and at most $4m/n$ neighbours, and before the last choice at most
$a(1+4m/n)\le n/4+s/8\le3n/8$ light labels are ruled out, so the greedy
choice succeeds. The set $N_Z(X)$ has at most $a\cdot4m/n\le s/8$ labels, all
outside $X$. Map $A$ bijectively onto $X$, give each label of $N_Z(X)$ an
isolated vertex of $P$ as its preimage, and extend arbitrarily to a
bijection. Every edge of $P$ has an end $x\in A$, mapped into $X$. If the
other end $y$ is in $A$, the image of the edge lies inside the independent
set $X$; otherwise $y$ is not isolated, so $\phi(y)\notin N_Z(X)\cup X$ and
$\phi(x)\phi(y)$ is not an edge of $Z$.
\end{proof}

\begin{proposition}\label{prop:onesided}
Let $p\in(0,1)$, $\rho\in(0,1]$ and $1\le a\le n/4$, and suppose that
\begin{equation}\label{eq:typreq}
 n(1-p)^a\ge48\Bigl(a\log n+\log\frac1\rho+1\Bigr).
\end{equation}
If $\mathcal P$ is a family with $\mu_p(\mathcal P)\ge\rho$ and $\tau(P)\le a$
for every $P\in\mathcal P$, then some $P\in\mathcal P$ packs with every
$n$-vertex graph $Z$ with $|E(Z)|\le n^2(1-p)^a/(64a)$.
\end{proposition}

\begin{proof}
In $G(n,p)$, a fixed $a$-set has a binomial number of common nonneighbours
with mean $\lambda=(n-a)(1-p)^a\ge\frac34n(1-p)^a$. By \eqref{eq:chernoff} it
has fewer than $\frac12n(1-p)^a\le\frac23\lambda$ of them with probability
at most $\exp(-n(1-p)^a/24)$. By a union bound over at most $n^a$ sets and
\eqref{eq:typreq}, some $a$-set has fewer than $\frac12n(1-p)^a$ common
nonneighbours with probability at most
$\exp(a\log n-n(1-p)^a/24)\le\rho^2e^{-2}<\rho$. So some graph $G$ has a
subgraph $J\in\mathcal P$ while every $a$-set of $G$ has at least
$\frac12n(1-p)^a$ common nonneighbours. Pad a minimum vertex cover of $J$ to
an $a$-set $A$. A common nonneighbour of $A$ in $G$ has no $J$-neighbour in
$A$, and every edge of $J$ meets $A$, so it is isolated in $J$. Thus $J$ has
$s\ge\frac12n(1-p)^a$ isolated vertices, and
$n^2(1-p)^a/(64a)\le ns/(32a)$. Lemma~\ref{lem:isolates} finishes the
proof.
\end{proof}

\subsection{Monotone graph properties}

Let $f$ be a nontrivial monotone increasing graph property on $n$ vertices,
and let $f^*$ be its dual, $f^*(J)=1-f(\overline J)$, again a nontrivial
monotone graph property. If $f(P)=1$ and $f^*(Z)=1$ then $P$ and $Z$ do not
pack: a packing would place a copy of $P$ inside $\overline Z$, and
monotonicity would give $f(\overline Z)=1$. If $p$ is the critical
probability of $f$, so that $\Prb[f(G(n,p))=1]=1/2$, then
$\Prb[f^*(G(n,1-p))=1]=1/2$ as well, because the complement of $G(n,1-p)$
is distributed as $G(n,p)$. A graph satisfies $f$ if and only if it contains
a minterm of $f$. Applying Corollary~\ref{cor:families} with $\rho=1/2$ to
the families of minterms of $f$ and of $f^*$ gives the following.

\begin{corollary}\label{cor:minterms}
Fix $\gamma\in(0,1/2]$. For all sufficiently large $n$, if $f$ is a monotone
graph property on $n$ vertices with critical probability in
$[\gamma,1-\gamma]$, then the minterms of $f$ or the minterms of $f^*$ fall
into more than $\exp\bigl(\tfrac12n^{1-C_\gamma/\log\log n}\bigr)$
isomorphism types.
\end{corollary}

Applying Corollary~\ref{cor:cover} to the families
$\{J:f(J)=1,\ \tau(J)\le a\}$ and $\{K:f^*(K)=1,\ \tau(K)\le b\}$ gives a
restriction on vertex covers instead, at any density.

\begin{corollary}\label{cor:cover-minterms}
Let $n\ge3$, let $f$ be a nontrivial monotone graph property on $n$
vertices, let $p\in[0,1]$, $\rho_0\in(0,1]$ and integers $a,b\ge1$. Suppose
that with probability at least $\rho_0$ the graph $G(n,p)$ has a subgraph
$J$ with $f(J)=1$ and $\tau(J)\le a$, and that with probability at least
$\rho_0$ the graph $G(n,1-p)$ has a subgraph $K$ with $f^*(K)=1$ and
$\tau(K)\le b$. Then
\[
 ab\log n>\frac n{8+4\log(1/\rho_0)} .
\]
\end{corollary}

The natural choice is the critical probability of $f$, where the
hypotheses say that typical positive witnesses of $f$ and of $f^*$ have
vertex covers of sizes at most $a$ and $b$. Both corollaries restrict
typical witnesses without bounding their sizes.

For query complexity we use the one-sided bound. Let $R_\eps(g)$ be the
least depth of a randomized decision tree (a probability distribution over
deterministic decision trees) that computes $g$ with error probability at
most $\eps$ on every input. Querying $f^*$ at $x$ is querying $f$ at the
complement of $x$, so $R_\eps(f^*)=R_\eps(f)$.

\begin{lemma}\label{lem:sensitivity}
Let $Q$ be a minterm of a monotone Boolean function $g$ and $\eps<1/2$.
Every randomized decision tree that computes $g$ with error at most $\eps$
makes at least $(1-2\eps)|Q|$ queries in expectation on input $Q$. In
particular $R_\eps(g)\ge(1-2\eps)|Q|$.
\end{lemma}

\begin{proof}
For $e\in Q$ we have $g(Q)=1\ne0=g(Q\setminus\{e\})$. Let $D_e$ be the event,
over the randomness of the tree, that the run on $Q$ does not query $e$. On
$D_e$ the runs on $Q$ and on $Q\setminus\{e\}$ follow the same path and give
the same output, which is wrong on one of the two inputs. Hence
$\Prb[D_e]\le2\eps$, and the expected number of queries on $Q$ is at least
$\sum_{e\in Q}\Prb[\overline{D_e}]\ge(1-2\eps)|Q|$.
\end{proof}

\begin{corollary}\label{cor:query}
Let $f$ be a nontrivial monotone graph property on $n$ vertices, and let
$p,\rho,a$ satisfy the hypotheses of Proposition~\ref{prop:onesided}.
Suppose that with probability at least $\rho$ the graph $G(n,p)$ has a
subgraph $J$ with $f(J)=1$ and $\tau(J)\le a$. Then for every $\eps<1/2$,
\[
 R_\eps(f)\ge(1-2\eps)\,\frac{n^2(1-p)^a}{64a} .
\]
\end{corollary}

\begin{proof}
Proposition~\ref{prop:onesided}, applied to the family
$\{J:f(J)=1,\ \tau(J)\le a\}$, gives a graph $P$ with $f(P)=1$ that packs
with every graph with at most $N=n^2(1-p)^a/(64a)$ edges. Let $Q$ be a
minterm of $f^*$. It does not pack with $P$, so $|E(Q)|>N$, and
Lemma~\ref{lem:sensitivity} gives $R_\eps(f)=R_\eps(f^*)\ge(1-2\eps)N$.
\end{proof}

Fix $\gamma\in(0,1/2]$, let $p\le1-\gamma$, and let $\rho$ be bounded below
by a positive constant. If $a$ is constant, \eqref{eq:typreq} holds for large
$n$ and Corollary~\ref{cor:query} gives $R_\eps(f)=\Omega(n^2)$. If
$a\le K\log\log n$, then $(1-p)^a\ge(\log n)^{-K\log(1/\gamma)}$ and
\[
 R_\eps(f)=\Omega_{\eps,\gamma,K}\Bigl(
 \frac{n^2}{(\log n)^{K\log(1/\gamma)}\log\log n}\Bigr).
\]
If $a\le c\log n$ with $c\log(1/\gamma)<1/2$, the bound is
$\Omega(n^{2-c\log(1/\gamma)}/\log n)$, polynomially above the general lower
bound $\Omega(n^{3/2})$ of Sun and Wang \cite{sw}. The hypothesis concerns
typical witnesses at density $p$, not the mere existence of one witness with
a small cover.

None of this is a general query lower bound. Conjectures~4.1 and~4.3 of
\cite{fkw} ask for conclusions about witness sizes with no restriction on
the number of isomorphism types or on vertex covers. A family of minterms of
size $o(n^2/\log n)$ can have linear vertex covers and more isomorphism
types than Corollary~\ref{cor:families} allows.

\paragraph{Questions.}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item What is the smallest $\alpha(n)$ for which
Conjecture~\ref{conj:fkw} holds? By Theorem~\ref{thm:main} and
Remark~\ref{rem:star}, $\log(1/\alpha(n))$ lies between
$n^{1-O(1/\log\log n)}$ and $O(n)$. Is $\alpha(n)=e^{-cn}$ enough for some
$c>0$?
\item Does Theorem~\ref{thm:main} hold when $p$ tends to $0$ or $1$ with $n$?
\item Can Theorem~\ref{thm:cover} be pushed to covers with
$ab\gg n/\log n$? Its proof compares the two families on one rectangle
$A\times B$ at a time and uses only independence across disjoint
rectangles; using the duality \eqref{eq:dualfeas} on all rectangles at once
is the natural next step.
\item Can the compatibility assignment of Lemma~\ref{lem:assignment} be
applied to a family of graphs directly, without passing to a single graph of
large appearance probability? Progress on Conjecture~4.3 of \cite{fkw}
would seem to need either this or cover control of the kind in
Theorem~\ref{thm:cover}.
\end{enumerate}

\end{document}